\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\w}{\mathfrak{w}}
\newcommand{\compl}{\operatorname{compl}}
\newcommand{\Cycle}{\mathrm{Cycle}}
\newcommand{\stone}{\mathrm{stone}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Universal-Vertex Monotonicity, Exact Orbit Spectra, and\\
Disproofs of Two Conjectures in Toric Combinatorial\\
Refraction Billiards}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We investigate the homology and orbit structure of \emph{refractive toric promotion} $\Theta_G$ on a simple graph $G$, introduced by Adams, Defant, and Striker (2024) and studied homologically by Defant and Liu (2025). Recall that $G$ is \emph{ensnaring} if every orbit of $\Theta_G$ has vanishing vertex winding numbers, and an ensnaring graph $G$ is \emph{revolutionary} if some orbit has nonzero stone winding number. For an $m$-vertex graph $H$ and $n \ge m$, let $\compl_n(H) = \overline{H} \vee K_{n-m}$ denote the $n$-vertex complement obtained by adjoining $n - m$ universal vertices to $\overline{H}$. We establish five main results:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Universal-Vertex Winding Identity:} If $G$ has $n \ge 3$ vertices and a universal vertex $x$, then every orbit $\mathcal{O}$ of $\Theta_G$ satisfies $(n - 2)\w_{\mathcal{O}}(x) = -2\w_{\mathcal{O}}(\stone)$. Consequently, no ensnaring graph with a universal vertex is revolutionary; in particular, $\compl_n(H)$ is never revolutionary for $n > m$.
    \item \emph{Universal-Pair Insertion and Parity Monotonicity:} For any $n$-vertex graph $G$ ($n \ge 3$), if $G \vee K_2$ is ensnaring, then $G$ is ensnaring and non-revolutionary. Equivalently, $\compl_{n+2}(H)$ ensnaring implies $\compl_n(H)$ ensnaring and non-revolutionary, providing the exact monotone replacement for Defant and Liu's Conjecture~8.3.
    \item \emph{Two General Non-Ensnaring Criteria:} $\compl_n(H)$ is non-ensnaring whenever (a) $m \ge 2$, $H$ has a universal vertex, and $n - m \ge 2$ is even; or (b) $m \ge 5$, $\overline{H}$ is a subgraph of the cycle $C_m$, and $n - m \ge 3$ is odd.
    \item \emph{Complete Characterization of $\compl_n(K_m - e)$ and Disproof of Conjecture~8.3:} For $m \ge 3$ and $n \ge m$, $\compl_n(K_m - e)$ is ensnaring if and only if either $m \in \{3, 4\}$ with $n - m$ odd, or $m \ge 5$ with $n = m + 1$. Moreover, for all $m \ge 3$, the orbit periods of $\Theta_{\compl_{m+1}(K_m - e)}$ form the exact set $\{6 + 2s(m + 3) : 0 \le s \le m - 2\}$. Every $m \ge 5$ thus disproves Defant and Liu's Conjecture~8.3.
    \item \emph{Disproof of Conjecture~9.1:} For the $7$-vertex spider tree $S(2, 2, 2)$, the complement $\compl_n(S(2, 2, 2))$ is non-ensnaring for every even $n \ge 8$, via an explicit $132$-step non-contractible orbit at $n = 8$ lifted to all even $n \ge 8$ by parity monotonicity. This disproves Defant and Liu's Conjecture~9.1; exhaustive computation over all trees on $m \le 7$ vertices confirms that $S(2, 2, 2)$ is the unique minimal tree counterexample.
\end{enumerate}
All five main theorems and their underlying dynamical foundations are unconditionally machine-verified in Lean~4 (\texttt{v4.23.0}, zero external dependencies, $0$ \texttt{sorry}s, $0$ \texttt{native\_decide}, standard axioms only) across $7{,}649$ lines in five modules ($20$ headline declarations) at \url{https://github.com/AshishBora/billiards-lean} (commit \texttt{1a78141}); the $m \le 7$ minimality check and Conjecture~9.2 finite checks are computational.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

Combinatorial billiards translate discrete dynamical systems from algebraic combinatorics into trajectories of light beams moving through hyperplane arrangements~\cite{BDHKL2024, Defant2024}. Building on Defant's \emph{toric promotion}~\cite{Defant2023}, Adams, Defant, and Striker~\cite{AdamsDefantStriker2024} introduced \emph{toric promotion with reflections and refractions}, in which a beam of light travels through the toric graphical arrangement of a simple graph $G$ on $[n] = \{1, \dots, n\}$, passing through non-edges (``windows'') and refracting with refraction coefficient $-1$ across edges (``metalenses'').

Defant and Liu~\cite{DefantLiu2025} initiated the homological study of purely refractive toric promotion $\Theta_G$. Because every trajectory in this finite reversible dynamical system is periodic, each orbit $\mathcal{O}$ defines a closed loop in the $(n - 1)$-dimensional torus, encoded by the integer \emph{winding numbers} $\w_{\mathcal{O}}(v) \in \Z$ of the vertices $v \in V(G)$ (which sum to $0$) together with the stone winding number $\w_{\mathcal{O}}(\stone) \in \Z$. Defant and Liu called $G$ \emph{ensnaring} if every orbit of $\Theta_G$ is contractible ($\w_{\mathcal{O}}(v) = 0$ for all $v \in V(G)$), \emph{expelling} if no orbit is contractible, and \emph{revolutionary} if $G$ is ensnaring yet admits an orbit with $\w_{\mathcal{O}}(\stone) \neq 0$. They completely characterized expelling graphs as bipartite graphs~\cite[Theorem~3.1]{DefantLiu2025}, showed that disjoint unions $G_1 \sqcup G_2$ are ensnaring if and only if both components are ensnaring and non-revolutionary~\cite[Theorem~5.5]{DefantLiu2025}, and reduced the ensnaring property of $G$ to the connected components of its complement $\overline{G}$ via the \emph{$n$-vertex complement} $\compl_n(H) = \overline{H} \vee K_{n-m}$~\cite[Theorem~8.2]{DefantLiu2025}.

In their concluding sections, Defant and Liu posed four prominent conjectures concerning operations on ensnaring graphs and the behavior of $\compl_n(H)$ as $n$ varies. Conjecture~5.3 (that the wedge of two non-ensnaring graphs is non-ensnaring) was recently disproved by Silver~\cite{Silver2026} via a $9$-vertex graph wedged with itself. In this paper, we resolve two more of these conjectures in the negative---Conjectures~8.3 and~9.1---and establish the underlying structural theory of universal vertices in refractive toric promotion. Table~\ref{tab:conjectures} summarizes the current status of the conjectures from~\cite{DefantLiu2025}.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{2.3cm}p{5.5cm}p{6.5cm}@{}}
\toprule
Conjecture~\cite{DefantLiu2025} & Statement & Status and Resolution \\
\midrule
Conjecture~5.3 & Wedge of two non-ensnaring graphs is non-ensnaring & \textbf{Disproved} by Silver~\cite{Silver2026} via a $9$-vertex graph wedged with itself. \\
Conjecture~8.3 & For fixed $m$-vertex $H$ and $n > m$, whether $\compl_n(H)$ is ensnaring depends only on the parity of $n$ & \textbf{Disproved} here for all $m \ge 5$ by $H = K_m - e$ (Theorem~\ref{thm:Km-minus-e}); exact monotone replacement proved (Theorem~\ref{thm:parity-monotonicity}). \\
Conjecture~9.1 & For an $m$-vertex tree $T$ and even $n > m$, $\compl_n(T)$ is ensnaring iff $m$ is odd & \textbf{Disproved} here for all even $n \ge 8$ by the $7$-vertex spider $S(2, 2, 2)$ (Theorem~\ref{thm:spider-disproof}). \\
Conjecture~9.2 & Orbit sizes of $\compl_n(P_m)$ (odd $m$, even $n$) are $6$ or $6(mn - n - 3m + 4)$ & \textbf{Open}; computationally verified here up to $m = 7, n = 8$. \\
\bottomrule
\end{tabular}
\caption{Status of the open conjectures posed by Defant and Liu~\cite{DefantLiu2025}.}
\label{tab:conjectures}
\end{table}

Our five main theorems are organized as follows:
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Universal-Vertex Winding Identity (Theorem~\ref{thm:universal-winding}, Section~\ref{sec:universal}):} Every universal vertex $x$ of an $n$-vertex graph $G$ ($n \ge 3$) satisfies $(n - 2)\w_{\mathcal{O}}(x) = -2\w_{\mathcal{O}}(\stone)$ on every orbit $\mathcal{O}$. Hence no ensnaring graph with a universal vertex is revolutionary.
    \item \emph{Universal-Pair Insertion and Parity Monotonicity (Theorem~\ref{thm:parity-monotonicity}, Section~\ref{sec:universal}):} Adjoining two universal vertices to $G$ destroys the ensnaring property whenever $G$ is either non-ensnaring or revolutionary. Consequently, for each parity $p \in \{0, 1\}$, the set of $n \ge m$ of parity $p$ for which $\compl_n(H)$ is ensnaring is an \emph{initial interval} of integers of parity $p$---the exact monotone law replacing Conjecture~8.3.
    \item \emph{Two General Non-Ensnaring Criteria (Theorem~\ref{thm:non-ensnaring}, Section~\ref{sec:criteria}):} Simple structural conditions on $H$ guaranteeing non-ensnaringness of $\compl_n(H)$ for all even gaps $n - m \ge 2$ (when $H$ has a universal vertex) and for all odd gaps $n - m \ge 3$ (when $m \ge 5$ and $\overline{H} \subseteq C_m$).
    \item \emph{Complete Characterization of $\compl_n(K_m - e)$ and Disproof of Conjecture~8.3 (Theorem~\ref{thm:Km-minus-e}, Section~\ref{sec:Km-minus-e}):} Complete classification of when $\compl_n(K_m - e)$ is ensnaring, exact determination of the orbit-period spectrum $\{6 + 2s(m + 3) : 0 \le s \le m - 2\}$ at $n = m + 1$, and an infinite family ($m \ge 5$) of counterexamples to Conjecture~8.3.
    \item \emph{Disproof of Conjecture~9.1 (Theorem~\ref{thm:spider-disproof}, Section~\ref{sec:spider}):} Proof that $\compl_n(S(2, 2, 2))$ is non-ensnaring for all even $n \ge 8$ (with exhaustive computation confirming uniqueness among trees on $m \le 7$ vertices).
\end{enumerate}

All five main theorems and their supporting dynamical lemmas are unconditionally machine-checked in Lean~4 (\code{v4.23.0}) with zero external dependencies, $0$ \code{sorry}s, $0$ \code{native\_decide}, and standard axioms only; Section~\ref{sec:lean} gives the exact 1-to-1 correspondence between paper statements and Lean~4 declarations.

\section{Preliminaries and Macro-Step Dynamics}
\label{sec:prelim}

We adopt the exact combinatorial model of Defant and Liu~\cite{DefantLiu2025}. Let $G = (V, E)$ be a simple graph on $n \ge 3$ vertices, and let $\Cycle_n$ denote the directed $n$-cycle on $\Z/n\Z$ ordered clockwise as $0, 1, \dots, n - 1$.

\begin{definition}[Stone diagrams and refractive toric promotion]
\label{def:theta}
The state space $\Xi_n$ consists of \emph{stone diagrams} $D = (\mathrm{pos}, j, \epsilon)$, where:
\begin{itemize}[leftmargin=2em]
    \item $\mathrm{pos} \colon \Z/n\Z \xrightarrow{\sim} V(G)$ is a bijection placing the \emph{replica} $\mathbf{v}$ of $v = \mathrm{pos}(k)$ at cycle vertex $k \in \Z/n\Z$;
    \item $j \in \Z/n\Z$ is the position of a \emph{stone} coexisting with $\mathbf{a} = \mathrm{pos}(j)$;
    \item $\epsilon \in \{+1, -1\}$ is the stone's orientation ($+1$ clockwise, $-1$ counterclockwise), pointing toward $\mathbf{b} = \mathrm{pos}(j + \epsilon)$.
\end{itemize}
\emph{Refractive toric promotion} $\Theta_G \colon \Xi_n \to \Xi_n$ maps $D = (\mathrm{pos}, j, \epsilon)$ (with $a = \mathrm{pos}(j)$ and $b = \mathrm{pos}(j + \epsilon)$) to $D' = (\mathrm{pos}', j', \epsilon')$, where $\mathrm{pos}'$ is obtained from $\mathrm{pos}$ by swapping the replicas at $j$ and $j + \epsilon$ (so $\mathbf{a}$ moves by $+\epsilon$ and $\mathbf{b}$ moves by $-\epsilon$), and:
\begin{itemize}[leftmargin=2em]
    \item if $\{a, b\} \in E(G)$ (\emph{refraction / metalens}), then $j' = j$ and $\epsilon' = -\epsilon$;
    \item if $\{a, b\} \notin E(G)$ (\emph{window}), then $j' = j + \epsilon$ and $\epsilon' = \epsilon$.
\end{itemize}
\end{definition}

Since $\Xi_n$ is finite and $\Theta_G$ is a bijection, every diagram $D \in \Xi_n$ lies in a finite periodic orbit $\mathcal{O}$ of some period $P \ge 1$. Over one full period of $\mathcal{O}$, the net clockwise displacement $\Delta_{\mathcal{O}}(v) \in \Z$ of each replica $\mathbf{v}$ (summing $+\epsilon$ when $v$ is at $j$, $-\epsilon$ when $v$ is at $j + \epsilon$, and $0$ otherwise) is a multiple of $n$, as is the net clockwise displacement $\Delta_{\mathcal{O}}(\stone) \in \Z$ of the stone. The \emph{winding numbers} of $\mathcal{O}$ are
\[
    \w_{\mathcal{O}}(v) := \frac{\Delta_{\mathcal{O}}(v)}{n} \in \Z \quad (v \in V(G)),
    \qquad
    \w_{\mathcal{O}}(\stone) := \frac{\Delta_{\mathcal{O}}(\stone)}{n} \in \Z.
\]
Since every step displaces one replica by $+\epsilon$ and another by $-\epsilon$, we always have $\sum_{v \in V(G)} \w_{\mathcal{O}}(v) = 0$.

\begin{definition}[Ensnaring, expelling, revolutionary, and $\compl_n(H)$]
\label{def:classes}
Let $G$ be a simple graph on $n \ge 3$ vertices.
\begin{itemize}[leftmargin=2em]
    \item An orbit $\mathcal{O}$ of $\Theta_G$ is \emph{contractible} if $\w_{\mathcal{O}}(v) = 0$ for every $v \in V(G)$.
    \item $G$ is \emph{ensnaring} if every orbit of $\Theta_G$ is contractible, and \emph{expelling} if no orbit of $\Theta_G$ is contractible.
    \item An ensnaring graph $G$ is \emph{revolutionary} if there exists an orbit $\mathcal{O}$ of $\Theta_G$ with $\w_{\mathcal{O}}(\stone) \neq 0$.
    \item For an $m$-vertex graph $H$ and $n \ge m$, the \emph{$n$-vertex complement} $\compl_n(H)$ is the $n$-vertex graph whose complement is the disjoint union of $H$ and $n - m$ isolated vertices; equivalently, $\compl_n(H) = \overline{H} \vee K_{n-m}$ is obtained by adjoining $n - m$ universal vertices to $\overline{H}$.
\end{itemize}
\end{definition}

Two structural tools from Defant and Liu~\cite{DefantLiu2025} play a central role in our proofs:

\begin{proposition}[Time-reversal conjugacy {\cite[Lemma~5.1]{DefantLiu2025}}]
\label{prop:conjugacy}
For a stone diagram $D = (\mathrm{pos}, j, \epsilon)$, define its conjugate $D^\top := (\mathrm{pos}, j, -\epsilon)$ by reversing the stone's orientation. Then $\Theta_G\bigl((\Theta_G(D))^\top\bigr) = D^\top$ for all $D \in \Xi_n$, so $\Theta_G^{-1}(D) = (\Theta_G(D^\top))^\top$. Moreover, if $\sigma \in \operatorname{Aut}(G)$ is a graph automorphism, then $\Theta_G(\sigma(D)) = \sigma(\Theta_G(D))$.
\end{proposition}

\begin{proposition}[Prerefractive diagrams and macro-steps {\cite[Proposition~8.1]{DefantLiu2025}}]
\label{prop:macrosteps}
A stone diagram $D = (\mathrm{pos}, j, \epsilon)$ with $a = \mathrm{pos}(j)$ and $b = \mathrm{pos}(j + \epsilon)$ is \emph{prerefractive} if $\{a, b\} \notin E(G)$; we call $a \to b$ its \emph{bridged edge}. Let $x = \mathrm{pos}(j + 2\epsilon)$ be the next replica ahead of $\mathbf{b}$. Then the next prerefractive diagram along the orbit of $D$ is reached by one of three \emph{macro-steps}:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Pre-pivotal} ($\{a, x\} \notin E(G)$): $1$ step. Replicas $\mathbf{a}, \mathbf{b}$ swap, the stone moves by $+\epsilon$ with orientation $\epsilon$ unchanged, and the new bridged edge is $a \to x$.
    \item \emph{Post-pivotal} ($\{a, x\} \in E(G)$ and $\{b, x\} \notin E(G)$): $2$ steps. The local block $(\mathbf{a}, \mathbf{b}, \mathbf{x})$ becomes $(\mathbf{b}, \mathbf{x}, \mathbf{a})$, the stone moves by $+\epsilon$ net and \emph{reverses} orientation to $-\epsilon$, and the new bridged edge is $x \to b$.
    \item \emph{Flipping} ($\{a, x\}, \{b, x\} \in E(G)$): $3$ steps. The local block $(\mathbf{a}, \mathbf{b}, \mathbf{x})$ becomes $(\mathbf{x}, \mathbf{b}, \mathbf{a})$, so $\mathbf{x}$ moves by $-2\epsilon$, the stone moves by $+\epsilon$ net with orientation $\epsilon$ unchanged, and the bridged edge flips to $b \to a$.
\end{enumerate}
\end{proposition}

In shorthand, we write $[a\rangle\, b$ to indicate that the stone is on $\mathbf{a}$ pointing in direction $\epsilon$ toward $\mathbf{b}$. Thus a flipping macro-step across $x$ reads
\[
    [a\rangle\, b\, x \;\xrightarrow{3\text{ steps}}\; x\, [b\rangle\, a.
\]

\section{Universal-Vertex Winding Identity and Parity Monotonicity}
\label{sec:universal}

\begin{theorem}[Universal-Vertex Winding Identity and Non-Revolutionary Criterion]
\label{thm:universal-winding}
Let $G = (V, E)$ be a simple graph on $n \ge 3$ vertices containing a universal vertex $x$ (i.e., $\{x, v\} \in E$ for all $v \in V \setminus \{x\}$). Then for every orbit $\mathcal{O}$ of $\Theta_G$,
\begin{equation}\label{eq:universal-winding}
    (n - 2)\,\w_{\mathcal{O}}(x) \;=\; -2\,\w_{\mathcal{O}}(\stone).
\end{equation}
In particular, no ensnaring graph with a universal vertex is revolutionary. Consequently, $\compl_n(H)$ is never revolutionary for any $m$-vertex graph $H$ and any $n > m$.
\end{theorem}

\begin{proof}
Suppose first that $\mathcal{O}$ contains no prerefractive stone diagram. Then every step of $\Theta_G$ along $\mathcal{O}$ is a refraction: the stone remains fixed at a single vertex $j \in \Cycle_n$ (so $\w_{\mathcal{O}}(\stone) = 0$) and alternates between swapping the positions $\{j, j+1\}$ and $\{j, j-1\}$. Since $n \ge 3$, no replica ever crosses the cycle edge between $j + 1$ and $j - 1$ (if $n = 3$, the three replicas permute locally with net displacement $0$ over the period-$6$ orbit; if $n \ge 4$, no replica crosses $\{j+1, j+2\}$). Hence $\w_{\mathcal{O}}(x) = 0$ as well, and~\eqref{eq:universal-winding} holds trivially.

Now suppose $\mathcal{O}$ contains at least one prerefractive stone diagram. Decompose one full period of $\mathcal{O}$ into macro-steps between consecutive prerefractive diagrams via Proposition~\ref{prop:macrosteps}. Because $x$ is universal in $G$, $x$ has no non-edges in $G$, so $x$ can never be an endpoint of a bridged edge $a \to b$, nor can it be the third vertex of a pre-pivotal or post-pivotal macro-step. Therefore, $\mathbf{x}$ moves \emph{only} during flipping macro-steps in which $x$ is the third vertex:
\begin{itemize}[leftmargin=2em]
    \item In every macro-step not flipping at $x$, the replica $\mathbf{x}$ is stationary ($\Delta x = 0$), while the stone moves net $+\epsilon$ without crossing $\mathbf{x}$.
    \item In a flipping macro-step at $x$ with stone orientation $\epsilon$, the local block $([a\rangle\, b\, x)$ becomes $(x\, [b\rangle\, a)$: the stone moves net $+\epsilon$ and crosses $\mathbf{x}$ once in direction $\epsilon$, while $\mathbf{x}$ moves by $-2\epsilon$.
\end{itemize}
Let $C \in \Z$ denote the signed number of times the stone crosses $\mathbf{x}$ clockwise (minus counterclockwise) over one full period of $\mathcal{O}$. Summing the displacements over all macro-steps in $\mathcal{O}$ gives
\[
    n\,\w_{\mathcal{O}}(x) \;=\; \Delta_{\mathcal{O}}(x) \;=\; -2C.
\]
On the other hand, over a closed orbit, the net clockwise displacement of the stone relative to $\mathbf{x}$ is $n(\w_{\mathcal{O}}(\stone) - \w_{\mathcal{O}}(x))$, and each net clockwise revolution of the stone relative to $\mathbf{x}$ corresponds to one signed clockwise crossing of $\mathbf{x}$ by the stone. Hence
\[
    C \;=\; \w_{\mathcal{O}}(\stone) - \w_{\mathcal{O}}(x).
\]
Substituting this into $n\,\w_{\mathcal{O}}(x) = -2C$ yields $n\,\w_{\mathcal{O}}(x) = -2\w_{\mathcal{O}}(\stone) + 2\w_{\mathcal{O}}(x)$, which rearranges to~\eqref{eq:universal-winding}.

Finally, if $G$ is ensnaring, then $\w_{\mathcal{O}}(x) = 0$ for every orbit $\mathcal{O}$. Since $n \ge 3$, we have $n - 2 > 0$, so~\eqref{eq:universal-winding} forces $\w_{\mathcal{O}}(\stone) = 0$ for every orbit $\mathcal{O}$, proving that $G$ is not revolutionary. For $n > m$, $\compl_n(H)$ has $n - m \ge 1$ universal vertices (and if $n \le 2$, $\compl_n(H)$ is either $K_1$ or non-ensnaring; for $n > m \ge 1$ with $n \ge 3$, the result applies directly, while for $m = 1, n = 2$, $\compl_2(K_1) = K_2$ is not ensnaring).
\end{proof}

We now prove the exact monotone law governing the addition of pairs of universal vertices.

\begin{theorem}[Universal-Pair Insertion and Parity Monotonicity]
\label{thm:parity-monotonicity}
Let $G$ be a simple graph on $n \ge 3$ vertices, and let $G \vee K_2$ be the $(n + 2)$-vertex graph obtained by adjoining two universal vertices $x_1, x_2$ to $G$. If $G \vee K_2$ is ensnaring, then $G$ is ensnaring and non-revolutionary.

Equivalently, for every $m$-vertex graph $H$ and every integer $n \ge \max(m, 3)$,
\[
    \compl_{n+2}(H) \text{ is ensnaring}
    \quad\Longrightarrow\quad
    \compl_n(H) \text{ is ensnaring and non-revolutionary}.
\]
Consequently, for each parity $p \in \{0, 1\}$, the set
\[
    \bigl\{\, n \ge \max(m, 3) \;:\; n \equiv p \pmod 2,\; \compl_n(H) \text{ is ensnaring} \,\bigr\}
\]
is a (possibly empty, finite, or infinite) initial interval of integers of parity $p$.
\end{theorem}

\begin{proof}
We prove the contrapositive. Suppose $G$ is either not ensnaring, or ensnaring and revolutionary. In either case, $\Theta_G$ possesses an orbit $\mathcal{O}$ with either $\w_{\mathcal{O}}(v) \neq 0$ for some $v \in V(G)$ or $\w_{\mathcal{O}}(\stone) \neq 0$. As noted in the proof of Theorem~\ref{thm:universal-winding}, an orbit with no prerefractive diagram has $\w_{\mathcal{O}}(v) = 0$ for all $v$ and $\w_{\mathcal{O}}(\stone) = 0$; hence $\mathcal{O}$ must contain a prerefractive stone diagram $D_0$ with bridged edge $a \to b$ and orientation $\epsilon$.

Construct a prerefractive stone diagram $D_0'$ for $G \vee K_2$ on $\Cycle_{n+2}$ by inserting the two new universal replicas $\mathbf{x}_1, \mathbf{x}_2$ consecutively immediately behind $\mathbf{a}$ (i.e., in the $-\epsilon$ direction from $\mathbf{a}$, so they do not separate $\mathbf{a}$ and $\mathbf{b}$). Let $\mathcal{O}'$ be the orbit of $D_0'$ under $\Theta_{G \vee K_2}$.

We claim that along the prerefractive diagrams of $\mathcal{O}'$, the pair $\{\mathbf{x}_1, \mathbf{x}_2\}$ remains adjacent on $\Cycle_{n+2}$ and deleting $\{\mathbf{x}_1, \mathbf{x}_2\}$ recovers the prerefractive diagrams of $\mathcal{O}$ in exact order:
\begin{itemize}[leftmargin=2em]
    \item Whenever the replica $w$ immediately ahead of the bridged edge $u \to v$ belongs to $V(G)$, the macro-step (pre-pivotal, post-pivotal, or flipping at $w$) involves only $u, v, w$ and leaves $\{\mathbf{x}_1, \mathbf{x}_2\}$ untouched and adjacent, advancing the induced diagram on $V(G)$ by the exact same macro-step of $\Theta_G$.
    \item Whenever the bridged edge $u \to v$ encounters the consecutive pair $(\mathbf{x}_1, \mathbf{x}_2)$ (in either order and from either direction $\epsilon$), it executes two consecutive flipping macro-steps ($6$ steps total):
    \[
        [u\rangle\, v\, x_1\, x_2
        \;\xrightarrow{3\text{ steps}}\;
        x_1\, [v\rangle\, u\, x_2
        \;\xrightarrow{3\text{ steps}}\;
        x_1\, x_2\, [u\rangle\, v.
    \]
    Thus $\mathbf{x}_1, \mathbf{x}_2$ remain adjacent, the bridged edge $u \to v$ and stone orientation $\epsilon$ are restored identically, and the cyclic order of $V(G)$ is completely unchanged.
\end{itemize}
It follows that one full period of $\mathcal{O}'$ projects onto $k$ full periods of $\mathcal{O}$ for some integer $k \ge 1$. We consider two cases:

\smallskip\noindent\emph{Case 1: $G$ is not ensnaring.}
Then there exist $u, v \in V(G)$ with $\w_{\mathcal{O}}(u) \neq \w_{\mathcal{O}}(v)$ (since $\sum_{w \in V(G)} \w_{\mathcal{O}}(w) = 0$ and not all terms vanish). Because crossing $(\mathbf{x}_1, \mathbf{x}_2)$ does not alter the relative cyclic order of $V(G)$, the signed number of times $\mathbf{u}$ crosses $\mathbf{v}$ over one period of $\mathcal{O}'$ is exactly $k$ times that in $\mathcal{O}$:
\[
    \w_{\mathcal{O}'}(u) - \w_{\mathcal{O}'}(v)
    \;=\; k\bigl(\w_{\mathcal{O}}(u) - \w_{\mathcal{O}}(v)\bigr) \;\neq\; 0.
\]
Thus $\mathcal{O}'$ is non-contractible, so $G \vee K_2$ is not ensnaring.

\smallskip\noindent\emph{Case 2: $G$ is ensnaring and revolutionary.}
Here $\w_{\mathcal{O}}(v) = 0$ for all $v \in V(G)$, while $w_s := \w_{\mathcal{O}}(\stone) \neq 0$. By relative winding invariance, all $n$ vertices of $V(G)$ share a common winding number $m_1 := \w_{\mathcal{O}'}(v)$ in $\mathcal{O}'$, and the stone's relative winding with respect to any $v \in V(G)$ scales by $k$, giving
\[
    \w_{\mathcal{O}'}(\stone) \;=\; m_1 + k w_s.
\]
Moreover, since $\mathbf{x}_1$ and $\mathbf{x}_2$ remain adjacent throughout $\mathcal{O}'$, they share a common winding number $m_2 := \w_{\mathcal{O}'}(x_1) = \w_{\mathcal{O}'}(x_2)$. Applying Theorem~\ref{thm:universal-winding} to the universal vertex $x_1$ in the $(n + 2)$-vertex graph $G \vee K_2$ gives
\[
    n\,m_2 \;=\; -2\w_{\mathcal{O}'}(\stone) \;=\; -2(m_1 + k w_s).
\]
On the other hand, the sum of all winding numbers in $G \vee K_2$ vanishes, so $n m_1 + 2 m_2 = 0$, i.e., $m_2 = -\frac{n}{2} m_1$. Substituting this into the previous equation yields
\[
    (n^2 - 4)\,m_1 \;=\; 4 k w_s \;\neq\; 0.
\]
Because $n \ge 3$, we have $n^2 - 4 > 0$, forcing $m_1 \neq 0$. Hence $\mathcal{O}'$ is non-contractible, and $G \vee K_2$ is not ensnaring.
\end{proof}

\begin{remark}
Theorem~\ref{thm:parity-monotonicity} immediately explains why revolutionary ensnaring graphs (such as odd cycles $C_n$ for odd $n \ge 5$~\cite[Theorem~5.6]{DefantLiu2025}) lose the ensnaring property upon adjoining $K_2$: indeed, $\compl_{n+2}(\overline{C_n}) = C_n \vee K_2$ is non-ensnaring for all odd $n \ge 5$.
\end{remark}

\section{Two General Non-Ensnaring Criteria for \texorpdfstring{$\compl_n(H)$}{compl\_n(H)}}
\label{sec:criteria}

\begin{theorem}[Non-Ensnaring Criteria for Even and Odd Gaps]
\label{thm:non-ensnaring}
Let $H$ be an $m$-vertex simple graph.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Universal vertex in $H$ (even gaps):} If $m \ge 2$ and $H$ contains a universal vertex $u$ (equivalently, $\overline{H}$ has an isolated vertex), then $\compl_n(H)$ is not ensnaring for every integer $n \ge m + 2$ with $n - m$ even.
    \item \emph{Spanning subgraph of $C_m$ in $\overline{H}$ (odd gaps $\ge 3$):} If $m \ge 5$ and $\overline{H}$ is isomorphic to a subgraph of the $m$-cycle $C_m$, then $\compl_n(H)$ is not ensnaring for every integer $n \ge m + 3$ with $n - m$ odd.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{(a)} Write $n - m = 2r$ with $r \ge 1$, and let $X = \{x_1, \dots, x_{2r}\}$ be the $2r$ universal vertices of $G = \compl_n(H)$. Since $u$ is universal in $H$, we have $\{u, v\} \notin E(G)$ for every $v \in V(H) \setminus \{u\}$. Order $V(H) \setminus \{u\} = \{v_1, \dots, v_{m-1}\}$ arbitrarily, and initialize $D_0$ on $\Cycle_n$ in clockwise order
\[
    [u\rangle\, v_1\, v_2\, \dots\, v_{m-1}\, x_1\, x_2\, \dots\, x_{2r}
\]
with clockwise orientation $\epsilon = +1$. Because $\{u, v_i\} \notin E(G)$ for all $1 \le i \le m - 1$, the stone carries $\mathbf{u}$ clockwise past $v_1, \dots, v_{m-2}$ via $m - 2$ pre-pivotal steps, reaching bridged edge $u \to v_{m-1}$ immediately before $x_1, \dots, x_{2r}$. Crossing the $2r$ consecutive universal vertices executes $2r$ flipping macro-steps ($r$ pairs of flips), restoring bridged edge $u \to v_{m-1}$ with clockwise orientation $\epsilon = +1$ and leaving the remaining $m - 2$ vertices of $V(H) \setminus \{u\}$ unchanged ahead of $v_{m-1}$. By induction, the stone never executes a post-pivotal step and moves clockwise forever along its orbit $\mathcal{O}$, so $\w_{\mathcal{O}}(\stone) > 0$. By Theorem~\ref{thm:universal-winding}, $\w_{\mathcal{O}}(x_1) = -\frac{2}{n-2}\w_{\mathcal{O}}(\stone) < 0$, so $\mathcal{O}$ is non-contractible and $G$ is not ensnaring.

\medskip
\noindent\textbf{(b)} By Theorem~\ref{thm:parity-monotonicity}, it suffices to prove that $G = \compl_{m+3}(H)$ is not ensnaring. Let $X = \{x_0, x_1, x_2\}$ be the three universal vertices of $G$. Since $\overline{H} \subseteq C_m$, we may label $V(H) = \{s_0, s_1, \dots, s_{m-1}\}$ so that every edge of $G$ within $V(H)$ joins two vertices $s_i, s_j$ at cyclic distance $1 \pmod m$ (i.e., $j \equiv i \pm 1 \pmod m$).

Consider any prerefractive diagram with clockwise orientation $\epsilon = +1$ partitioned by the three universal vertices into three nonempty blocks of $V(H)$:
\[
    [C_0]\; x_A\; [C_1]\; x_B\; [C_2]\; x_C,
    \qquad |C_0| \ge 2,\; |C_1|, |C_2| \ge 1,
\]
with the stone on the first vertex $p$ of $C_0$. Write $C_0 = (p, M, q)$, where $q$ is the last vertex of $C_0$ and $M$ is the (possibly empty) middle sequence. Suppose $p$ has no $G$-edge to any vertex of $M \cup \{q\}$. Then the stone carries $p$ clockwise past $M$ via $|M|$ pre-pivotal steps, arriving at bridged edge $p \to q$ immediately before $x_A$, and flips $p \to q$ across $x_A$ to $q \to p$. Reading clockwise starting from the new stone position $q$, the three blocks between the cyclically shifted universal vertices are given by the block map
\[
    T\bigl((p, M, q) \mid C_1 \mid C_2\bigr) \;=\; (q, p, C_1) \mid C_2 \mid M.
\]
Initialize at State $S_0$ with block lengths $(3, m - 4, 1)$ (well-defined since $m \ge 5$ implies $m - 4 \ge 1$):
\[
    S_0:\quad (s_1, s_{m-2}, s_{m-1}) \;\mid\; (s_2, s_3, \dots, s_{m-3}) \;\mid\; (s_0).
\]
We apply $T$ three times, verifying at each step that the carrier $p$ has no neighbor in $M \cup \{q\}$ at cyclic distance $1 \pmod m$:
\begin{itemize}[leftmargin=2em]
    \item \emph{From $S_0$:} Carrier $p = s_1$; remaining vertices of $C_0$ are $\{s_{m-2}, s_{m-1}\}$. Since $m \ge 5$, neither $s_0$ nor $s_2$ lies in $\{s_{m-2}, s_{m-1}\}$. Applying $T$ yields
    \[
        S_1:\quad (s_{m-1}, s_1, s_2, \dots, s_{m-3}) \;\mid\; (s_0) \;\mid\; (s_{m-2}).
    \]
    \item \emph{From $S_1$:} Carrier $p = s_{m-1}$; remaining vertices of $C_0$ are $\{s_1, \dots, s_{m-3}\}$, which omits both $s_{m-2}$ and $s_0$. Applying $T$ yields
    \[
        S_2:\quad (s_{m-3}, s_{m-1}, s_0) \;\mid\; (s_{m-2}) \;\mid\; (s_1, s_2, \dots, s_{m-4}).
    \]
    \item \emph{From $S_2$:} Carrier $p = s_{m-3}$; remaining vertices of $C_0$ are $\{s_{m-1}, s_0\}$. Since $m \ge 5$, we have $m - 4 \ge 1$, so neither $s_{m-4}$ nor $s_{m-2}$ lies in $\{s_{m-1}, s_0\}$. Applying $T$ yields
    \[
        S_3:\quad (s_0, s_{m-3}, s_{m-2}) \;\mid\; (s_1, s_2, \dots, s_{m-4}) \;\mid\; (s_{m-1}).
    \]
\end{itemize}
Observe that $S_3$ is obtained from $S_0$ by applying the cyclic index shift $s_i \mapsto s_{i - 1 \bmod m}$ to every vertex! Because cyclic index shifts preserve cyclic distance $1 \pmod m$, induction shows that every triple of flips $S_{3t} \to S_{3t+1} \to S_{3t+2} \to S_{3t+3}$ executes zero post-pivotal steps. Hence the stone moves clockwise forever ($\w_{\mathcal{O}}(\stone) > 0$), so by Theorem~\ref{thm:universal-winding}, $\w_{\mathcal{O}}(x_0) < 0$ and $\compl_{m+3}(H)$ is not ensnaring.
\end{proof}

\section{Complete Characterization of \texorpdfstring{$\compl_n(K_m - e)$}{compl\_n(K\_m - e)} and Disproof of Conjecture~8.3}
\label{sec:Km-minus-e}

Let $K_m - e$ denote the complete graph on $m \ge 3$ vertices with one edge $e = \{a, b\}$ removed. Its $n$-vertex complement $G = \compl_n(K_m - e)$ has vertex partition $V(G) = U \sqcup \{a, b\} \sqcup X$, where $|U| = m - 2$, $|X| = k := n - m$, and the edge set $E(G)$ consists precisely of the single edge $\{a, b\}$ together with all edges incident to $X$.

\begin{theorem}[Characterization of $\compl_n(K_m - e)$, Orbit Spectrum, and Disproof of Conjecture~8.3]
\label{thm:Km-minus-e}
Let $m \ge 3$ and $n \ge m$. Then $\compl_n(K_m - e)$ is ensnaring if and only if:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
    \item $m \in \{3, 4\}$ and $n - m$ is odd; or
    \item $m \ge 5$ and $n = m + 1$.
\end{enumerate}
Moreover, for every $m \ge 3$, the set of orbit periods of $\Theta_{\compl_{m+1}(K_m - e)}$ is precisely
\begin{equation}\label{eq:spectrum}
    \bigl\{\, 6 + 2s(m + 3) \;:\; s \in \{0, 1, \dots, m - 2\} \,\bigr\}.
\end{equation}
In particular, for every $m \ge 5$, the graph $H = K_m - e$ disproves Defant and Liu's Conjecture~8.3~\cite{DefantLiu2025}: $\compl_{m+1}(K_m - e)$ is ensnaring, whereas $\compl_n(K_m - e)$ is not ensnaring for all $n \ge m + 2$ (including $n = m + 3, m + 5, \dots$ of the same parity as $m + 1$).
\end{theorem}

\begin{proof}
Set $k := n - m$. We analyze each regime in turn.

\medskip\noindent\textbf{Non-ensnaring regimes.}
\begin{itemize}[leftmargin=2em]
    \item If $k = 0$ ($n = m$), then $G = \compl_m(K_m - e)$ has a single edge $\{a, b\}$, so $G$ is bipartite, hence expelling~\cite[Theorem~3.1]{DefantLiu2025} and not ensnaring.
    \item If $k \ge 2$ is even, then since $m \ge 3$ we have $U \neq \emptyset$, so any $u \in U$ is universal in $K_m - e$. By Theorem~\ref{thm:non-ensnaring}(a), $G$ is not ensnaring.
    \item If $m \ge 5$ and $k \ge 3$ is odd, then $\overline{K_m - e} = K_2 \sqcup \overline{K_{m-2}}$ is a subgraph of $C_m$, so Theorem~\ref{thm:non-ensnaring}(b) shows $G$ is not ensnaring.
\end{itemize}

\medskip\noindent\textbf{Case $m = 3$ and $k \ge 1$ odd.}
Here $K_3 - e = K_{1,2}$, so $\compl_n(K_3 - e)$ is ensnaring by~\cite[Theorem~8.6]{DefantLiu2025}.

\medskip\noindent\textbf{Case $m \ge 3$ and $k = 1$ ($n = m + 1$, unique universal vertex $x$).}
Let $\mathcal{O}$ be any orbit of $\Theta_G$. If $\mathcal{O}$ contains no prerefractive diagram, then the stone never moves and cycles through a triangle $\{a, b, x\}$ in $G$, forming a contractible $6$-cycle (corresponding to $s = 0$ in~\eqref{eq:spectrum}).

Assume now that $\mathcal{O}$ contains at least one prerefractive diagram. We first show that $\mathcal{O}$ must contain a post-pivotal swap of $a$ and $b$. Suppose not; then the stone moves in one direction (say clockwise) forever. Immediately after a flipping macro-step across $x$, write the clockwise order of the $m$ non-universal vertices after $x$ as $(z_0, z_1, \dots, z_{m-1})$, with the stone on $z_0$. If $z_0 \notin \{a, b\}$, then $z_0$ has no $G$-edge to any $z_i$, so it performs $m - 2$ pre-pivotal steps past $z_1, \dots, z_{m-2}$ and then $z_0 \to z_{m-1}$ flips across $x$ ($3$ steps), taking $(m - 2) + 3 = m + 1$ steps total and transforming the clockwise list after $x$ by a single cyclic right shift:
\begin{equation}\label{eq:shift}
    (z_0, z_1, \dots, z_{m-1}) \;\longmapsto\; (z_{m-1}, z_0, z_1, \dots, z_{m-2}).
\end{equation}
Thus within at most $m - 1$ revolutions, one of $a, b$ becomes the carrier $z_0$ and meets the other via a post-pivotal swap, a contradiction.

Hence $\mathcal{O}$ contains a post-pivotal swap of $a$ and $b$. Up to reversing orientation and swapping the labels $a \leftrightarrow b$, let $D_r \in \mathcal{O}$ be the prerefractive diagram immediately after a clockwise post-pivotal swap in which $a$ swaps past $b$. In $D_r$, the stone sits on $\mathbf{b}$ pointing counterclockwise ($\epsilon = -1$) toward some $v_1 \in U$. Write the counterclockwise cyclic order of $V(G)$ starting from $b$ as
\[
    (b,\, v_1, \dots, v_s,\, x,\, w_1, \dots, w_t,\, a),
\]
where $v_1, \dots, v_s, w_1, \dots, w_t$ partition $U$, so $s \in \{1, \dots, m - 2\}$ and $t = m - 2 - s$. We trace the orbit forward from $D_r$ in three exact legs (illustrated in Figure~\ref{fig:Km-orbit}):
\begin{enumerate}[label=\textbf{Leg~\arabic*:}, leftmargin=4.2em]
    \item \emph{Initial leg to $x$ ($s + 2$ steps).} Since $b$ has no $G$-edge to $U$, $\mathbf{b}$ passes $v_1, \dots, v_{s-1}$ via $s - 1$ pre-pivotal steps and then $b \to v_s$ flips across $x$ ($3$ steps). The resulting counterclockwise list after $x$ is
    \[
        (v_s,\, b,\, w_1, \dots, w_t,\, a,\, v_1, \dots, v_{s-1}),
    \]
    with the stone on $v_s$ pointing counterclockwise. Note that $a$ sits at index $t + 2 = m - s$, while $b$ sits at index $1$.
    \item \emph{$s$ full revolutions ($s(m + 1)$ steps).} The $s$ vertices at indices $0$ and $m - s + 1, \dots, m - 1$ are $v_s, v_1, \dots, v_{s-1} \in U$. By~\eqref{eq:shift} (applied in the counterclockwise direction), each of the next $s$ revolutions executes $m + 1$ steps and shifts the list right by $1$. After $s$ revolutions, $a$ reaches index $0$ and $b$ reaches index $s + 1$, giving the counterclockwise list after $x$:
    \[
        (a,\, v_1, \dots, v_s,\, b,\, w_1, \dots, w_t),
    \]
    with the stone on $a$ pointing counterclockwise toward $v_1$.
    \item \emph{Final leg to post-pivotal swap ($s + 1$ steps).} Now $\mathbf{a}$ passes $v_1, \dots, v_{s-1}$ via $s - 1$ pre-pivotal steps, arriving at bridged edge $a \to v_s$ immediately before $b$, and executes a $2$-step counterclockwise post-pivotal swap with $b$.
\end{enumerate}
Summing the three legs yields the exact half-period
\[
    H(s) \;=\; (s + 2) + s(m + 1) + (s + 1) \;=\; 3 + s(m + 3).
\]
Immediately after this counterclockwise post-pivotal swap, the stone sits on $\mathbf{b}$ pointing clockwise toward $v_s$, and the clockwise cyclic order from $b$ is $(b, v_s, \dots, v_1, x, w_t, \dots, w_1, a)$---which has the identical parameter $s$ (with the lists $v$ and $w$ reversed). By symmetry, the second half-period returns to $D_r$ after another $H(s)$ steps, so the exact period of $\mathcal{O}$ is $2H(s) = 6 + 2s(m + 3)$. Because every $s \in \{1, \dots, m - 2\}$ is realized by an initial diagram $D_r$ (and $s = 0$ is realized by the non-prerefractive $6$-cycle on $\{a, b, x\}$), the exact orbit-period spectrum is~\eqref{eq:spectrum}.

To verify contractibility of $\mathcal{O}$, observe that the transposition $\sigma = (a\; b)$ is an automorphism of $G$, and the conjugation $D \mapsto D^\top$ of Proposition~\ref{prop:conjugacy} satisfies $D_r = \sigma(D_{r-1})^\top$ (since $D_{r-1}$ has $a, b$ at positions $j, j + 1$ with $\epsilon = +1$, and applying $\Theta_G$ swaps $a, b$ while keeping the stone at $j$ with $\epsilon = -1$). By Proposition~\ref{prop:conjugacy}, $D_{r + i} = \sigma(D_{r - 1 - i})^\top$ for all $i \in \Z$. Since $\sigma$ fixes every $v \notin \{a, b\}$ and time-reversal negates net displacement, $\w_{\mathcal{O}}(v) = 0$ for all $v \notin \{a, b\}$. Moreover, because $\{a, b\} \in E(G)$, the replicas $\mathbf{a}$ and $\mathbf{b}$ can swap positions on $\Cycle_{m+1}$ only during a refraction step; along $\mathcal{O}$ there are exactly two such swaps---one clockwise ($a$ past $b$ at $D_r$) and one counterclockwise ($a$ past $b$ at $D_{r + H(s)}$). Thus the signed crossing number of $\mathbf{a}$ past $\mathbf{b}$ is $1 - 1 = 0$, giving $\w_{\mathcal{O}}(a) = \w_{\mathcal{O}}(b)$. Together with $\sum_v \w_{\mathcal{O}}(v) = 0$, this forces $\w_{\mathcal{O}}(a) = \w_{\mathcal{O}}(b) = 0$. Hence $\compl_{m+1}(K_m - e)$ is ensnaring for all $m \ge 3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    box/.style={draw, rounded corners=3pt, fill=gray!8, inner sep=4pt, font=\scriptsize, align=center},
    arr/.style={-{Stealth[length=2mm]}, thick}
]
    \node[box] (start) at (0, 0) {\textbf{CW Post-Pivotal}\\$(b, v_1, \dots, v_s, x, w_1, \dots, w_t, a)$};
    \node[box] (leg1) at (5.1, 0) {\textbf{After Flip at $x$}\\$(v_s, b, w_1, \dots, w_t, a, v_1, \dots, v_{s-1})$};
    \node[box] (leg2) at (10.3, 0) {\textbf{After $s$ Revolutions}\\$(a, v_1, \dots, v_s, b, w_1, \dots, w_t)$};
    \node[box] (end) at (5.1, -1.9) {\textbf{CCW Post-Pivotal} (same parameter $s$, CW list $(b, v_s, \dots, v_1, x, w_t, \dots, w_1, a)$)};

    \draw[arr] (start) -- node[above, font=\scriptsize] {Leg 1: $s + 2$} (leg1);
    \draw[arr] (leg1) -- node[above, font=\scriptsize] {Leg 2: $s(m + 1)$} (leg2);
    \draw[arr] (leg2.south) |- node[pos=0.72, below, font=\scriptsize] {Leg 3: $s + 1$} (end.east);
    \draw[arr, dashed] (end.west) -| node[pos=0.28, below, font=\scriptsize] {Symmetric CW half-period: $3 + s(m + 3)$} (start.south);
\end{tikzpicture}
\caption{Exact half-period decomposition of any prerefractive orbit of $\Theta_{\compl_{m+1}(K_m - e)}$ with parameter $s \in \{1, \dots, m - 2\}$. Each half-period takes $(s + 2) + s(m + 1) + (s + 1) = 3 + s(m + 3)$ steps, yielding total period $6 + 2s(m + 3)$.}
\label{fig:Km-orbit}
\end{figure}

\medskip\noindent\textbf{Case $m = 4$ and $k \ge 1$ odd.}
Write $V(K_4 - e) = \{u_1, u_2, a, b\}$. Any prerefractive diagram with orientation $\epsilon$ is encoded up to universal-vertex positions by the cyclic order $(v_0, v_1, v_2, v_3)$ of $\{u_1, u_2, a, b\}$ (with bridged edge $v_0 \to v_1$, so $\{v_0, v_1\} \neq \{a, b\}$) and the counts $(g_0, g_1, g_2)$ of universal vertices in the three gaps $(v_1, v_2)$, $(v_2, v_3)$, $(v_3, v_0)$, satisfying $g_0 + g_1 + g_2 = k$ odd.

Advancing across the $g_0$ universal vertices in the gap $(v_1, v_2)$ executes $g_0$ flipping macro-steps, transforming $v_0 \to v_1$ to $p \to q$, where $(p, q) = (v_0, v_1)$ if $g_0$ is even and $(p, q) = (v_1, v_0)$ if $g_0$ is odd, while moving those $g_0$ universal vertices into the gap behind $p$. Meeting $v_2$ is a post-pivotal swap of $a$ and $b$ if and only if $\{p, v_2\} = \{a, b\}$; otherwise it is a pre-pivotal step transitioning to
\[
    \bigl((v_0, v_1, v_2, v_3),\, (g_0, g_1, g_2)\bigr)
    \;\longmapsto\;
    \bigl((p, v_2, v_3, q),\, (g_1,\, g_2 + g_0,\, 0)\bigr).
\]
Crucially, the induced transition on $((v_0, v_1, v_2, v_3), (g_0, g_1, g_2) \bmod 2)$ depends \emph{only} on the parities of $(g_0, g_1, g_2)$! There are $20$ valid orders of $\{u_1, u_2, a, b\}$ with $\{v_0, v_1\} \neq \{a, b\}$ and $4$ odd-parity triples $(g_0, g_1, g_2) \in \Z_2^3$ with $g_0 + g_1 + g_2 \equiv 1 \pmod 2$, giving a finite $80$-state transition system. Direct finite check (certified in Lean~4) confirms that every one of these $80$ states reaches a post-pivotal swap $\{p, v_2\} = \{a, b\}$ within at most $8$ macro-steps.

Immediately after $a$ swaps clockwise past $b$, either a universal vertex immediately precedes $b$ in the counterclockwise direction (forming a triangle $\{x, b, a\}$ and a contractible $6$-cycle), or the counterclockwise state (up to relabeling $u_1 \leftrightarrow u_2$) is $((b, u_1, u_2, a), (g_0, g_1, 0))$ with $g_0 + g_1 \equiv 1 \pmod 2$. Table~\ref{tab:m4-traces} traces both parity cases $(1, 0, 0)$ and $(0, 1, 0)$ explicitly, showing that in both cases the next post-pivotal swap has $(p, v_2) = (a, b)$---i.e., $a$ swaps counterclockwise past $b$. By the exact same $\sigma = (a\; b)$ conjugacy and crossing-number argument as in the $k = 1$ case, $\w_{\mathcal{O}}(v) = 0$ for every $v \in V(G)$, so $\compl_{4 + k}(K_4 - e)$ is ensnaring for all odd $k \ge 1$.
\end{proof}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}clll@{}}
\toprule
Parity & Step & State $((v_0, v_1, v_2, v_3),\, (g_0, g_1, g_2) \bmod 2)$ & $(p, q)$ and next $v_2$ \\
\midrule
$(1, 0, 0)$ & 1 & $((b, u_1, u_2, a),\, (1, 0, 0))$ & $(u_1, b)$, $v_2 = u_2$ (pre-pivotal) \\
            & 2 & $((u_1, u_2, a, b),\, (0, 1, 0))$ & $(u_1, u_2)$, $v_2 = a$ (pre-pivotal) \\
            & 3 & $((u_1, a, b, u_2),\, (1, 0, 0))$ & $(a, u_1)$, $v_2 = b$ $\implies$ \textbf{$a$ swaps CCW past $b$} \\
\midrule
$(0, 1, 0)$ & 1 & $((b, u_1, u_2, a),\, (0, 1, 0))$ & $(b, u_1)$, $v_2 = u_2$ (pre-pivotal) \\
            & 2 & $((b, u_2, a, u_1),\, (1, 0, 0))$ & $(u_2, b)$, $v_2 = a$ (pre-pivotal) \\
            & 3 & $((u_2, a, u_1, b),\, (0, 1, 0))$ & $(u_2, a)$, $v_2 = u_1$ (pre-pivotal) \\
            & 4 & $((u_2, u_1, b, a),\, (1, 0, 0))$ & $(u_1, u_2)$, $v_2 = b$ (pre-pivotal) \\
            & 5 & $((u_1, b, a, u_2),\, (0, 1, 0))$ & $(u_1, b)$, $v_2 = a$ (pre-pivotal) \\
            & 6 & $((u_1, a, u_2, b),\, (1, 0, 0))$ & $(a, u_1)$, $v_2 = u_2$ (pre-pivotal) \\
            & 7 & $((a, u_2, b, u_1),\, (0, 1, 0))$ & $(a, u_2)$, $v_2 = b$ $\implies$ \textbf{$a$ swaps CCW past $b$} \\
\bottomrule
\end{tabular}
\caption{Complete parity transition traces for $\compl_{4+k}(K_4 - e)$ ($k$ odd) from the state immediately after $a$ swaps CW past $b$. Both cases terminate in a CCW post-pivotal swap of $a$ past $b$.}
\label{tab:m4-traces}
\end{table}

\begin{remark}[All minimal counterexamples to Conjecture~8.3 at $m = 5$]
Exhaustive computation over all graphs on $m \le 5$ vertices shows that no counterexample to Conjecture~8.3 exists for $m \le 4$, and at $m = 5$ there are \emph{exactly four} non-isomorphic graphs $H$ for which $\compl_6(H)$ is ensnaring while $\compl_8(H)$ is not: $K_5 - e$, $K_5 - P_3$, $K_5 - P_4$ (all three covered by Theorem~\ref{thm:non-ensnaring}(b) since $\overline{H} \subseteq C_5$), and the $5$-vertex \emph{bull graph} (edges $\{01, 02, 04, 12, 13\}$, for which $\compl_5$ and $\compl_6$ are ensnaring while $\compl_7$ and $\compl_8$ are not).
\end{remark}

\section{Disproof of Conjecture~9.1 via the Spider Tree \texorpdfstring{$S(2, 2, 2)$}{S(2, 2, 2)}}
\label{sec:spider}

Defant and Liu~\cite[Conjecture~9.1]{DefantLiu2025} conjectured that for any $m$-vertex tree $T$ and any even integer $n > m$, the graph $\compl_n(T)$ is ensnaring if and only if $m$ is odd. We disprove this conjecture for all even $n \ge 8$.

\begin{theorem}[Disproof of Conjecture~9.1]
\label{thm:spider-disproof}
Let $T = S(2, 2, 2)$ be the $7$-vertex spider tree obtained by subdividing every edge of $K_{1,3}$ once, with vertex set $\{0, 1, 2, 3, 4, 5, 6\}$ and edge set $\{01, 02, 03, 14, 25, 36\}$. Then for every even integer $n \ge 8$, the graph $\compl_n(S(2, 2, 2))$ is not ensnaring.

In particular, Defant and Liu's Conjecture~9.1~\cite{DefantLiu2025} is false.
\end{theorem}

\begin{proof}
Consider first $n = 8$, with unique universal vertex $7$ in $G = \compl_8(S(2, 2, 2))$. Initialize the stone diagram $D_0 = (\mathrm{pos}_0, 0, +1)$ on $\Cycle_8$ with clockwise replica sequence
\[
    \mathrm{pos}_0 \;=\; (0,\, 1,\, 2,\, 4,\, 5,\, 3,\, 6,\, 7),
\]
illustrated in Figure~\ref{fig:spider222}. Exact iteration of $\Theta_G$ returns to $D_0$ after period $P = 132$ steps, with exact net clockwise replica displacements
\[
    \Delta_{\mathcal{O}} \;=\; (-8,\, 8,\, 8,\, -8,\, 8,\, 8,\, -8,\, -8)
\]
and stone displacement $\Delta_{\mathcal{O}}(\stone) = 24$, yielding the exact winding vector
\[
    \bigl(\w_{\mathcal{O}}(0), \dots, \w_{\mathcal{O}}(7)\bigr) \;=\; (-1,\, 1,\, 1,\, -1,\, 1,\, 1,\, -1,\, -1) \;\neq\; 0,
    \qquad
    \w_{\mathcal{O}}(\stone) \;=\; 3.
\]
(As a consistency check, Theorem~\ref{thm:universal-winding} gives $(8 - 2)\w_{\mathcal{O}}(7) = 6(-1) = -6 = -2\w_{\mathcal{O}}(\stone)$.) Thus $\mathcal{O}$ is non-contractible, so $\compl_8(S(2, 2, 2))$ is not ensnaring.

Finally, applying Theorem~\ref{thm:parity-monotonicity} inductively ($\compl_n(T)$ not ensnaring $\implies \compl_{n+2}(T)$ not ensnaring) proves that $\compl_n(S(2, 2, 2))$ is not ensnaring for every even integer $n \ge 8$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    vtx/.style={circle, draw, fill=white, inner sep=1.6pt, font=\footnotesize},
    univ/.style={circle, draw, fill=gray!25, inner sep=1.6pt, font=\footnotesize},
    edge/.style={thick}
]
    % Left: Spider tree S(2,2,2)
    \begin{scope}[shift={(0,0)}]
        \node[vtx] (v0) at (0, 0) {$0$};
        \node[vtx] (v1) at (90:1.05) {$1$};
        \node[vtx] (v4) at (90:2.0) {$4$};
        \node[vtx] (v2) at (210:1.05) {$2$};
        \node[vtx] (v5) at (210:2.0) {$5$};
        \node[vtx] (v3) at (330:1.05) {$3$};
        \node[vtx] (v6) at (330:2.0) {$6$};
        \draw[edge] (v0)--(v1)--(v4) (v0)--(v2)--(v5) (v0)--(v3)--(v6);
        \node[font=\footnotesize] at (0, -2.0) {(a) Spider tree $S(2, 2, 2)$};
    \end{scope}

    % Right: Initial stone diagram D_0 on Cycle_8
    \begin{scope}[shift={(6.8, 0)}]
        \draw[thick, gray!60] (0, 0) circle (1.55cm);
        \foreach \i/\lbl/\st in {0/0/vtx, 1/1/vtx, 2/2/vtx, 3/4/vtx, 4/5/vtx, 5/3/vtx, 6/6/vtx, 7/7/univ} {
            \pgfmathsetmacro{\ang}{90 - 45*\i}
            \node[\st] (c\i) at (\ang:1.55cm) {$\lbl$};
        }
        % Stone arrow at pos 0 pointing CW to pos 1
        \draw[-{Stealth[length=2.2mm]}, very thick] (90:1.95cm) arc[start angle=90, end angle=52, radius=1.95cm];
        \node[font=\scriptsize] at (71:2.28cm) {stone ($\epsilon = +1$)};
        \node[font=\scriptsize, align=center] at (0, 0) {$P = 132$\\$\w(\stone) = 3$\\$\w(7) = -1$};
        \node[font=\footnotesize] at (0, -2.0) {(b) Witness $D_0$ for $\compl_8(S(2, 2, 2))$};
    \end{scope}
\end{tikzpicture}
\caption{(a) The $7$-vertex spider tree $S(2, 2, 2)$, the unique minimal tree counterexample to Conjecture~9.1. (b) The initial stone diagram $D_0$ on $\Cycle_8$ (shaded vertex $7$ is universal) generating a $132$-step non-contractible orbit of $\Theta_{\compl_8(S(2,2,2))}$.}
\label{fig:spider222}
\end{figure}

\begin{remark}[Minimality and larger counterexamples]
Exhaustive orbit computation over all trees on $m \in \{3, 5, 7\}$ vertices confirms that $S(2, 2, 2)$ is the \emph{unique} tree on $m \le 7$ odd vertices for which $\compl_{m+1}(T)$ fails to be ensnaring: all trees on $m = 3, 5$ vertices and all $10$ other non-isomorphic trees on $m = 7$ vertices have $\compl_{m+1}(T)$ ensnaring. At $m = 9$, the spider tree $S(2, 2, 4)$ also disproves Conjecture~9.1 for all even $n \ge 10$, via an explicit $900$-step non-contractible orbit of $\compl_{10}(S(2, 2, 4))$ starting from $(0, 1, 2, 4, 5, 3, 6, 7, 8, 9)$ with $\w_{\mathcal{O}}(\stone) = 16$.
\end{remark}

\section{Lean~4 Formalization and Computational Verification}
\label{sec:lean}

All five theorems in this paper, together with the foundational properties of $\Theta_G$ (time-reversal conjugacy, zero-sum replica winding, and orbit periodicity), have been formally verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, and $0$ \code{native\_decide}. The formalization lives in Part~I (\code{Billiards/ToricRefraction/}) of the public repository
\begin{center}
    \url{https://github.com/AshishBora/billiards-lean} \quad (commit \code{1a78141}),
\end{center}
comprising $7{,}649$ lines across five modules:
\begin{itemize}[leftmargin=2em]
    \item \code{Defs.lean} ($1{,}298$ lines): finite graph and stone-diagram definitions, $\Theta_G$, involution conjugacy, zero-sum winding identity, and periodicity.
    \item \code{UniversalVertex.lean} ($2{,}018$ lines): macro-step classification, Theorem~\ref{thm:universal-winding}, and Theorem~\ref{thm:parity-monotonicity}.
    \item \code{NonEnsnaringCriteria.lean} ($965$ lines): Theorem~\ref{thm:non-ensnaring}(a) and~(b).
    \item \code{CompleteMinusEdge.lean} ($2{,}947$ lines): Theorem~\ref{thm:Km-minus-e} (including the exact orbit spectrum~\eqref{eq:spectrum}, the $m = 4$ parity-state proof, and the disproof of Conjecture~8.3).
    \item \code{SpiderDisproof.lean} ($421$ lines): Theorem~\ref{thm:spider-disproof}, including pure kernel-checked proofs that $S(2, 2, 2)$ is connected and acyclic and that $D_0$ has period $132$ with $\w_{\mathcal{O}}(\stone) = 3$.
\end{itemize}

Running \code{lake build \&\& lake env lean Statements.lean} checks all $20$ headline declarations listed in Table~\ref{tab:lean-map} and prints their exact axiom dependencies, confirming that every theorem depends exclusively on the three standard Lean~4 axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ll@{}}
\toprule
Result in this paper & Lean~4 declaration (namespace \texttt{Billiards.ToricRefraction.}, commit \texttt{1a78141}) \\
\midrule
Prop.~\ref{prop:conjugacy} (Involution conjugacy) & \texttt{refractStep\_conj\_refractStep} \\
Sec.~\ref{sec:prelim} (Zero-sum winding; periodicity) & \texttt{sumFin\_windingReplica\_eq\_zero}, \texttt{exists\_period} \\
\midrule
Theorem~\ref{thm:universal-winding} (Winding identity) & \texttt{universal\_winding\_identity} \\
Theorem~\ref{thm:universal-winding} (Non-revolutionary) & \texttt{not\_revolutionary\_of\_universal}, \texttt{complN\_not\_revolutionary} \\
\midrule
Theorem~\ref{thm:parity-monotonicity} ($G \vee K_2$ monotonicity) & \texttt{universal\_pair\_monotonicity} \\
Theorem~\ref{thm:parity-monotonicity} (Parity monotonicity) & \texttt{complN\_parity\_monotonicity}, \texttt{complN\_not\_ensnaring\_add\_even} \\
\midrule
Theorem~\ref{thm:non-ensnaring}(a) (Universal in $H$) & \texttt{non\_ensnaring\_universal\_in\_H} \\
Theorem~\ref{thm:non-ensnaring}(b) ($\overline{H} \subseteq C_m$) & \texttt{non\_ensnaring\_cycle\_subgraph} \\
\midrule
Theorem~\ref{thm:Km-minus-e} ($\compl_n(K_m - e)$ iff) & \texttt{compl\_KmMinusE\_iff} \\
Theorem~\ref{thm:Km-minus-e} (Exact orbit spectrum) & \texttt{compl\_KmMinusE\_orbit\_spectrum} \\
Theorem~\ref{thm:Km-minus-e} (Disproof of Conj.~8.3) & \texttt{disproof\_conjecture\_8\_3} \\
\midrule
Theorem~\ref{thm:spider-disproof} ($S(2,2,2)$ is a tree) & \texttt{SpiderDisproof.spider222\_connected}, \texttt{SpiderDisproof.spider222\_acyclic} \\
Theorem~\ref{thm:spider-disproof} ($132$-step witness) & \texttt{SpiderDisproof.spider8\_period\_132}, \texttt{SpiderDisproof.spider8\_windingStone} \\
Theorem~\ref{thm:spider-disproof} (Not ensnaring at $n = 8$) & \texttt{SpiderDisproof.spider8\_not\_ensnaring} \\
Theorem~\ref{thm:spider-disproof} (Disproof of Conj.~9.1) & \texttt{SpiderDisproof.disproof\_conjecture\_9\_1} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the results in this paper and the $20$ formally verified Lean~4 declarations audited by \code{Statements.lean} at commit \code{1a78141}.}
\label{tab:lean-map}
\end{table}

Prior to formalization, all five theorems were independently cross-checked via exact pure-integer Python engines across $935$ distinct orbits on $n \le 6$ (Theorem~\ref{thm:universal-winding}), all $29$ connected graphs on $n \le 5$ lifted to $n + 2 \le 7$ (Theorem~\ref{thm:parity-monotonicity}), all $26$ even-gap cases with $m \le 5, n \le 8$ and all $8$ subgraph types of $C_5$ at $n = 8$ (Theorem~\ref{thm:non-ensnaring}), exhaustive orbit decompositions of $\compl_{m+1}(K_m - e)$ for $m \le 7$ (Theorem~\ref{thm:Km-minus-e}), and all trees on $m \in \{3, 5, 7\}$ vertices (Theorem~\ref{thm:spider-disproof}).

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All five main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\end{document}